\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.08in,headheight=16pt]{geometry}
\IfFileExists{glyphtounicode.tex}{\input{glyphtounicode}\pdfgentounicode=1}{}
\usepackage{amsmath,amsthm,amssymb,microtype,xcolor,fancyhdr,url}
\definecolor{pine}{RGB}{10,89,84}
\usepackage[colorlinks,allcolors=pine,pdftitle={Symmetric regular Hadamard matrices at almost every even parameter},pdfauthor={Jeffery Kline}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Dbar}{\leavevmode\rlap{\kern-0.07em\raise0.62ex\hbox{\vrule height 0.085ex depth 0pt width 0.36em}}D}
\newcommand{\tr}{^{\mathsf T}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Symmetric regular Hadamard matrices\\at almost every even parameter\par}
\vspace{10pt}
{\large Jeffery Kline\par}
\vspace{4pt}
{\small January 2, 2027\\[3pt]Version 1.0.0\quad\href{https://doi.org/10.5281/zenodo.25910755}{doi:10.5281/zenodo.25910755}\\[2pt]First public release and DOI: January 2, 2027 (UTC)\par}
\end{center}
\vspace{6pt}
\begin{abstract}

For almost every even $u$ we construct a symmetric regular Hadamard matrix of order $4u^2$, with every row and column summing to $2u$. For every $\varepsilon>0$ there are $O_\varepsilon(X(\log\log X)^{-1+\varepsilon})$ exceptions up to $X$. Whether every order $4u^2$ admits a regular Hadamard matrix remains open even without symmetry.

Goethals and Seidel construct such matrices from Hadamard matrices of order $2u$. Young's theorem that almost every multiple of eight is a Hadamard order thus covers almost every $u$ divisible by four. For the other half of the even integers, $u\equiv2\pmod4$, the starting order is four times an odd number. Whether almost all such orders are Hadamard orders is open. The earlier results we found for regular matrices cover only a set of density zero in this class.

We extend the construction by allowing zeros in the starting matrix. Its rows remain orthogonal, and each row has exactly one nonzero entry in each group of columns. We combine this labelled weighing matrix with two smaller Hadamard matrices, one symmetric and one regular.

We build the weighing matrices in layers. Each records the column permutations we chose at every step. For every fixed $C>0$ and almost every even $u$, this gives more than $V^{CV}$ inequivalent symmetric regular Hadamard matrices of order $V=4u^2$ under independent signed permutations of rows and columns. Muzychuk's construction gives at most $V^{(1/2+o(1))V}$ matrices from a single Hadamard matrix of order $2u$.

The proofs use unrefereed preprints by Young and Farrell. Lean~4 checks the matrix constructions behind the existence theorem, taking their inputs as hypotheses.
\end{abstract}

\section*{Introduction}

A Hadamard matrix of order $n$ is an $n\times n$ matrix $H$ with entries $\pm1$ and $HH\tr=nI$. It is \emph{regular} if all its row and column sums are equal. A regular Hadamard matrix of order greater than one has order $4u^2$ and line sums $\pm2u$; taken with positive line sum, these matrices are the same objects as Menon designs with parameters $(4u^2,2u^2-u,u^2-u)$. It is not known whether every order $4u^2$ carries a regular Hadamard matrix. A symmetric regular Hadamard matrix with diagonal $+1$ and line sums $2u$ is the same as a strongly regular graph with parameters $(4u^2,2u^2-u,u^2-u,u^2-u)$, through $H=J-2A$.

We consider matrices that are symmetric as well as regular. Infinite families of them have long been known \cite{GS,WW72,MX06,HX10}. Goethals and Seidel turned a Hadamard matrix of order $t$ into a symmetric regular one of order $t^2$, with constant diagonal \cite[Theorem 4.4]{GS}. Young proved that almost every multiple of eight is the order of a Hadamard matrix \cite{Young}. Together these give symmetric regular matrices of order $4u^2$ for almost every $u$ divisible by $4$. When $u\equiv2\pmod4$, the construction of Goethals and Seidel needs a Hadamard matrix of order $2u$, which is $4$ times an odd number, and whether almost every such order is a Hadamard order is open. We found no earlier result giving symmetric, or even regular, Hadamard matrices of order $4u^2$ for almost every $u\equiv2\pmod4$; the sets we found have density zero, for example $u=2P$ for almost every prime $P\equiv1\pmod8$, which follows from the construction of Goethals and Seidel and Farrell's Hadamard matrices of order $4P$ \cite{Farrell4P}, using the dyadic nonvanishing result (G) invoked there.

\subsection*{Results}

We prove that almost every even $u$ has a symmetric regular Hadamard matrix of order $4u^2$, with the same rate as Young's theorem (Theorem~\ref{thm:existence}): the exceptions up to $X$ number $O_\varepsilon(X(\log\log X)^{-1+\varepsilon})$. The new case is $u\equiv2\pmod4$, and the proof treats all even $u$ at once.

We also count these matrices. Let $\mathcal H(V)$ be the number of symmetric regular Hadamard matrices of order $V=4u^2$ up to independent signed permutations of rows and columns. For almost every even $u$,
\[
 \log\mathcal H(V)\ge c\,V\log V\,\log\log V\,e^{-\sqrt{\log\log\log V}}
\]
(Theorem~\ref{thm:count}). In particular $\mathcal H(V)\ge\exp(C\,V\log V)$ for every fixed $C$. A count of size $\exp(cV\log V)$ already follows from an earlier construction. Muzychuk's construction of strongly regular graphs from affine designs \cite{Muzychuk07}, which generalizes those of Wallis \cite{Wallis71} and Fon-Der-Flaass \cite{FDF02}, applies to any Hadamard matrix of order $t$ with $4\mid t$ and gives graphs on $V=t^2$ vertices. Muzychuk states a count of order $\exp(cV)$ for these, as do Cameron and Stark for a related family \cite{CS02}. His counting formula \cite[Proposition 3.5]{Muzychuk07}, combined with an elementary bound on automorphism groups, gives $\exp((\frac12-o(1))V\log V)$ inequivalent symmetric regular matrices of order $t^2$ for every Hadamard order $t$ (Section~\ref{sec:muzychuk}); we found this consequence nowhere in print. With Young's theorem it applies to almost every $u\equiv0\pmod4$. Theorem~\ref{thm:count} improves on it in two ways. It covers $u\equiv2\pmod4$, where Muzychuk's construction needs a Hadamard matrix of order $2u$. And its exponent exceeds every fixed multiple of $V\log V$, whereas Muzychuk's whole family for a fixed input has at most $\exp(\frac12V\log V+O(V))$ members.

Odd $u$ are not covered. For odd $u$ symmetric regular matrices are known for special families, for example $u=m^2$ with $m$ odd from the symmetric Bush-type matrices of Muzychuk and Xiang \cite{MX06}.

\subsection*{The construction}

The proof has three parts. First, a \emph{transfer} theorem (Theorem~\ref{thm:transfer}) generalizes the construction of Goethals and Seidel. Let $t$ be even. A real weighing matrix $R(t,b)$ of weight $t$ and order $tb$ whose columns carry $t$ labels, $b$ columns for each label, with one nonzero entry per label in each row, together with a symmetric Hadamard matrix and a regular Hadamard matrix of order $b^2$, gives a symmetric regular Hadamard matrix of order $(tb)^2$. The case $b=1$ is the construction of Goethals and Seidel in substance. Second, for almost every odd $m$ we write $m=\ell nr$ with primes $\ell$ and $r$ and build a matrix $R(2\ell n,2r)$. A \emph{product} (Proposition~\ref{prop:product}) combines a balanced matrix of weight $\ell$ with Farrell's matrices $R(2n,2d')$ \cite{Farrell}, and padding brings the width to $2r$ for a prime $r$. Third, the matrices of order $4r^2$ come from a symmetric construction of the notes \cite{Vatskishan}, which we prove (Theorem~\ref{thm:propus}), and from the regular matrices of Xia and Liu and of Xia, Xia and Seberry \cite{XL,XXS}.

The analytic input is Farrell's theorem on paired widths \cite{Farrell}, which rests on Young's method \cite{Young}. Both are recent preprints that have not been refereed. We use Farrell's Theorem~1 as stated, averaged over an auxiliary prime, and for the count we prove a version on a shorter range of primes (Proposition~\ref{prop:narrow}, Appendix~\ref{app:narrow}). The balanced matrices come from a lemma of the Hadamard Lab preprint \cite[Lemma 4.1]{Lab}, which its authors call provisional. Its matrices have entries in $\{0,\pm1,\pm i\}$; Appendix~\ref{app:balanced} gives a complete proof with real entries.

The count uses the same product many times over (Section~\ref{sec:stack}). Each layer of the product leaves free permutations of columns, and these choices can be recovered from the final stacked labelled matrix, with its row order fixed.

\subsection*{What may be reused}

The transfer theorem (Theorem~\ref{thm:transfer}) needs no number theory. Its inputs are labelled weighing matrices $R(t,b)$ with $t$ even, one symmetric and one regular Hadamard matrix of order $b^2$; its output is a symmetric regular Hadamard matrix of order $(tb)^2$. For $b=2$ both fixed inputs can be the matrix $J-2I$ of order $4$, so any construction of matrices $R(t,2)$ gives symmetric regular Hadamard matrices of order $4t^2$. The product (Proposition~\ref{prop:product}) applies to every balanced matrix. The stacking argument (Proposition~\ref{prop:layer}) applies to the window matrices of Section~\ref{sec:stack}, or to matrices with the same pattern multiplicities and a distinguishing choice of reserved rows. The recovery bound of Proposition~\ref{prop:transfercount} applies to any family of inputs of the transfer in which no two members are equivalent under permutations of columns within labels. The balanced matrices of Theorem~\ref{thm:balanced} exist for every large odd weight $\ell$, have real entries and an odd parameter, and are obtained for any $\ell\ge7$ with a suitable representation as a sum of four squares (Appendix~\ref{app:balanced}). Section~\ref{sec:muzychuk} gives a count for every Hadamard order $t$, independent of the rest of the paper. The matrix constructions behind Theorem~\ref{thm:existence} are checked in Lean~4 \cite{lean4}, using Mathlib \cite{mathlib}, with their inputs as hypotheses; the README lists what is covered.

\subsection*{What the theorems do not say}

The theorems concern almost every even $u$; they give no explicit $u\equiv2\pmod4$ beyond what the construction yields for a given factorization, and no statement for odd $u$. Both rely on the unrefereed preprints \cite{Young,Farrell}, whose statements we use, and on Sardari's strong approximation theorem \cite{Sardari} in Appendix~\ref{app:balanced}.

\section{Notation and the cited inputs}\label{sec:inputs}

All matrices are real unless we say otherwise. A \emph{weighing matrix} of weight $t$, a positive integer, is a square matrix $W$ of positive order with entries in $\{0,1,-1\}$ and $WW\tr=tI$; then $W\tr W=tI$ as well. A \emph{Hadamard matrix} of order $v$ is a weighing matrix of weight $v$, so it has no zero entry. It is \emph{regular} if all its row and column sums are equal. The common sum $s$ then satisfies $s^2=v$, and $v=4u^2$, $s=\pm2u$ when $v>1$. We always take $s=2u$, replacing the matrix by its negative if necessary; at order one we take $[1]$.

Following Young \cite{Young}, we write $R(t,b)$, with $t$ and $b$ positive integers, for a weighing matrix of weight $t$ and order $tb$ whose columns carry $t$ labels such that every row has exactly one nonzero entry on the columns of each label. Counting nonzero entries shows that each label has $b$ columns, and $b$ is called the \emph{width}. We number the columns of a label by $b$ \emph{slots}, so a column is a pair (label, slot). Direct sums with common labels add widths: $R(t,b)$ and $R(t,b')$ give $R(t,b+b')$.

We call a weighing matrix $F$ of odd weight $\ell$ \emph{balanced with parameter $d$} if it has order $4\ell d$, its columns carry $2\ell$ labels with $2d$ columns each, the labels seen by any row are distinct, and every $\ell$-set of labels is the label set of as many rows as its complement, the number being even.

We use the following results of others.

\begin{itemize}
\item[(I1)] \emph{Packets.} For every large $X$ there is a power of two $B=B(X)\ge8$ with $\log B=O(11^{\log^*X})$ such that there is a packet of order $B$ and length $n$, and hence a matrix $R(2n,B/2)$, for every $n\le4X$ \cite[Section 2.1]{Young}. Here and below $\log$ is the natural logarithm, and $\log^*X$ is the number of times the binary logarithm must be applied to $X$ until the result is at most $2$. The method is Kolpakov's \cite{Kolpakov}.
\item[(I2)] \emph{Skew conference matrices.} These are matrices $C$ of order $a$ with zero diagonal, entries $\pm1$ elsewhere, $C\tr=-C$ and $CC\tr=(a-1)I$. Put $g=16^{6B}$ and $M=128g^3$. If $g\mid a$ and $1\le a\le4X$, there is a skew conference matrix of order $a$, and adding the identity gives a Hadamard matrix of order $a$ \cite[(2.2) and Lemma 3.1(i)]{Young}.
\item[(I3)] \emph{Farrell's theorem.} Fix $0<\delta\le1/10$ and $\varepsilon>0$. For all but $O_{\delta,\varepsilon}(X(\log\log X)^{-1+\varepsilon})$ odd $h\in[X,2X]$ there is a prime $r\mid h$ with $\exp((\log X)^{9/10})<r\le X^\delta$ such that $n=h/r\equiv-1\pmod M$ and $R(2n,2d')$ exists for some odd $d'\le r^{1/3}$ \cite[Theorem 1]{Farrell}.
\item[(I4)] \emph{Balanced matrices.} There is an absolute constant $C$ such that for every large odd $\ell$ there is a balanced matrix of weight $\ell$ with an odd parameter $d\le\ell^C$ \cite[Lemma 4.1]{Lab}. The source allows fourth roots of unity; Appendix~\ref{app:balanced} gives a proof with real entries.
\item[(I5)] \emph{Regular matrices.} For every prime $r\equiv1\pmod4$ there is a regular Hadamard matrix of order $4r^2$ \cite{XL,XXS}.
\end{itemize}

The papers \cite{Young,Farrell,Lab} are recent preprints and have not been refereed, as far as we know; \cite{Farrell} calls itself a draft for review, and \cite{Lab} asks to be regarded as provisional. Our theorems depend on them to the extent stated here.

\section{The transfer}\label{sec:transfer}

Goethals and Seidel turn a Hadamard matrix of order $t$ into a regular symmetric one of order $t^2$ \cite{GS}. The next theorem replaces the matrix of order $t$ by a labelled weighing matrix and makes up the difference with fixed matrices of order $b^2$. The case $b=1$ is theirs in substance.

\begin{theorem}[Transfer]\label{thm:transfer}
Let $t$ be even and $N=tb$. Suppose there are a symmetric Hadamard matrix $S$ and a regular Hadamard matrix $K$, both of order $b^2$. Let $W_1,\dots,W_N$ be any $N$ matrices $R(t,b)$, equal or not. Then there is a symmetric regular Hadamard matrix of order $N^2$ built from them by \eqref{eq:block} and a diagonal conjugation.
\end{theorem}

\begin{proof}
We take $K$ with positive line sum $b$, replacing it by $-K$ if necessary; for $b=1$ this means $K=[1]$. Let $C$ be the set of labels, and index the matrices $W_i$ and their columns by pairs $(c,v)$ of a label and a slot. Let $\sigma$ be an involution of $C$ without fixed points, and choose from each pair $\{c,\sigma(c)\}$ one member. For labels $c,a$ let $K_{ca}$ be a Hadamard matrix of order $b^2$ whose rows and columns are indexed by pairs of slots: $K_{ca}=S$ unless $a=\sigma(c)$, and $K_{c\sigma(c)}$ is $K$ or $K\tr$ according to whether $c$ was chosen or not. Then $K_{ac}=K_{ca}\tr$ for all $a,c$.

Define a matrix $D$ of order $N^2$ by
\[
 D_{((c,v),(a,s)),\,((a,u),(c,z))}=K_{ca}[(v,s),(u,z)],
\]
all other entries being zero. The rows with labels $(c,a)$ meet only the columns with labels $(a,c)$, in the block $K_{ca}$. So $D$ is symmetric and $D^2=b^2I$. Put $A=\bigoplus_iW_i$. Then $AA\tr=A\tr A=tI$, and $M=ADA\tr$ satisfies
\[
 M\tr=M,\qquad M^2=AD(A\tr A)DA\tr=tb^2AA\tr=N^2I.
\]
Write $W_i^{(a)}$ for the $b$ columns of $W_i$ with label $a$, and $K_{ca}[v,u]$ for the $b\times b$ block of $K_{ca}$ with first slots $v$ and $u$. For $i=(c,v)$ and $h=(a,u)$ the corresponding block of $M$ is
\begin{equation}\label{eq:block}
 M_{ih}=W_i^{(a)}\,K_{ca}[v,u]\,\bigl(W_h^{(c)}\bigr)\tr.
\end{equation}
Each row of $W_i^{(a)}$ and of $W_h^{(c)}$ has one nonzero entry, a sign. Hence every entry of $M$ is a product of three signs, and $M$ is a symmetric Hadamard matrix.

To make it regular, let $\delta$ be the vector with $\delta_{((c,v),(a,s))}=1$ if $a=\sigma(c)$ and $0$ otherwise. The blocks $K_{c\sigma(c)}$ have row sums $b$, so $D\delta=b\delta$. The vector $x=A\delta$ has entries $\pm1$, because each row of $W_i$ has one nonzero entry on the label $\sigma(c)$. Moreover $Mx=AD(A\tr A)\delta=tb\,A\delta=Nx$. With $\Delta=\operatorname{diag}(x)$, the matrix $\Delta M\Delta$ is a symmetric Hadamard matrix with $\Delta M\Delta\mathbf1=\Delta Mx=N\mathbf1$.
\end{proof}

\section{Multiplying the weight}\label{sec:product}

Farrell's theorem controls the residue class of $n$, and in the next sections we need an extra prime factor to adjust it. The following proposition multiplies the weight of a labelled matrix. The alignment of complementary rows that makes it work is due to \cite[Section 4.2]{Lab}, whose equation (4.2) is a statement of this kind over the fourth roots of unity at widths supplied by a sum of two matrices. We need real entries and the small odd width.

\begin{proposition}\label{prop:product}
A balanced matrix of weight $\ell$ with parameter $d$ and a matrix $R(2n,2d')$ give a matrix $R(2\ell n,2dd')$.
\end{proposition}

\begin{proof}
Let $F$ be the balanced matrix. Complementary label sets are distinct and occur equally and evenly often, so the $4\ell d$ rows of $F$ can be indexed by triples $(j,x,\beta)$ with $1\le j\le\ell d$, $x\in\{0,1\}$ and $\beta\in\{0,1\}$ such that the label set of row $(j,x,\beta)$ depends only on $(j,\beta)$ and the sets for $\beta=0,1$ are complementary. Let $W$ be the matrix $R(2n,2d')$. Group its labels into $n$ pairs and write its columns as $(g,\beta,x,z)$, where $g$ is a pair, $\beta$ a member of the pair, and $(x,z)\in\{0,1\}\times\{1,\dots,d'\}$ a slot. For a row $y$ of $W$, a label $\lambda$ and a slot $e$ of $F$ put
\[
 Y_{(j,y),\,((g,\lambda),(e,z))}=\sum_{\beta,x}W_{y,(g,\beta,x,z)}\,F_{(j,x,\beta),(\lambda,e)} .
\]
The matrix $Y$ has order $\ell d\cdot4nd'=(2\ell n)(2dd')$. It is the product of $\ell d$ diagonal copies of $W$ with $nd'$ diagonal copies of $F$, for suitable orders of the rows and columns, so $YY\tr=2n\ell I$.

Fix a row $(j,y)$ and a label $(g,\lambda)$. In the pair $g$ the row $y$ of $W$ has one nonzero entry for $\beta=0$ and one for $\beta=1$. They select two rows of $F$ with the same $j$ and with different $\beta$. The label sets of these rows are complementary, so exactly one of the two sees $\lambda$, in exactly one column. Thus $Y$ has one nonzero entry, a sign, on each of its $2\ell n$ labels.
\end{proof}

\begin{lemma}\label{lem:padding}
Let $B\ge8$ be a power of two, $e$ an odd positive integer and $r\ge eB/4$. Then $R(t,2e)$ and $R(t,B/2)$ give $R(t,2r)$.
\end{lemma}

\begin{proof}
Choose $0\le i<B/4$ with $ie\equiv r\pmod{B/4}$. Then $2r=i\cdot2e+j\cdot B/2$ with an integer $j\ge0$. Take the direct sum of $i$ copies of the first matrix and $j$ copies of the second.
\end{proof}

\section{The symmetric input}\label{sec:propus}

\begin{theorem}[Kumar \cite{Vatskishan}; {\cite[Theorem 17]{DKKOS}}]\label{thm:propus}
Let $q\equiv1\pmod8$ be a prime power. If there is a Hadamard matrix of order $(q-1)/2$, there is a symmetric Hadamard matrix of order $4q$.
\end{theorem}

This theorem is due to Kumar \cite{Vatskishan}, and the survey of \Dbar okovi\'c, Kotsireas, Kumar, \'O Cath\'ain and Seberry states it as Theorem 17 \cite{DKKOS}. It goes back to Yamada \cite[Theorem 3]{Yamada89}, who obtained an ordinary Hadamard matrix of order $4q$ under the same hypothesis, and to Seberry and Yamada, who from a symmetric Hadamard matrix of order $(q-1)/2$ obtained symmetric Williamson-type matrices of order $q$ \cite[Corollary 29(ii)]{SY90}. With the repeated matrices in their construction, the propus array of Seberry and Balonin \cite{SB17} gives a symmetric Hadamard matrix of order $4q$. The survey gives no proof, so we include one.

\begin{proof}
Put $n=(q-1)/2$, a multiple of four, and let $\chi$ be the quadratic character of $\mathbb F_q$ with $\chi(0)=0$. Since $\chi(-1)=1$, the matrix $(\chi(x-y))_{x,y}$ is symmetric, and its square is $qI-J$: for $x\ne z$ the quotient $(x-y)/(z-y)$ runs over all elements except $1$ as $y$ runs over the elements other than $z$.

Let $\gamma$ be a primitive element, $s_i=\gamma^{2i}$ and $t_i=\gamma^{1-2i}$ for $i$ modulo $n$; these are the nonzero squares and the nonsquares. Put $U_1=-(\chi(s_i-s_j))$ and $U_2=(\chi(s_i-t_j))$. The entries depend only on $i-j$ and on $i+j$ respectively, so $U_1$ is a symmetric circulant, $U_2$ is symmetric and back-circulant, and $U_1U_2$ is again back-circulant, hence symmetric, which gives $U_1U_2=U_2U_1$. The zeros of $U_1$ are on its diagonal, and $U_2$ has none. For a nonzero square $s$, the sums of $\chi(s-y)$ over the nonzero squares $y$ and over the nonsquares add up to $-\chi(s)=-1$, and their difference is $\sum_y\chi(y)\chi(s-y)=-1$. So they are $-1$ and $0$, and
\[
 U_1\mathbf1=\mathbf1,\qquad U_2\mathbf1=0,\qquad U_1^2+U_2^2=qI-2J,
\]
the last by restricting the square of $(\chi(x-y))$ to the nonzero squares.

Let $e$ be the all-ones row of length $2n$, $J_2$ the all-ones matrix of order two, and
\[
 P_1=\begin{pmatrix}1&-e\\-e\tr&U_1\otimes J_2\end{pmatrix},\quad
 P_2=\begin{pmatrix}1&e\\e\tr&U_2\otimes J_2\end{pmatrix},\quad
 P_3=\begin{pmatrix}1&e\\e\tr&0\end{pmatrix},
\]
\[
 H_0=\begin{pmatrix}P_1&P_3&P_3&P_2\\P_3&P_2&-P_1&-P_3\\P_3&-P_1&-P_2&P_3\\P_2&-P_3&P_3&-P_1\end{pmatrix}.
\]
The symmetric matrices $P_1,P_2,P_3$ commute by the identities above, so $H_0^2=I_4\otimes(P_1^2+P_2^2+2P_3^2)$. In the bracket the corner is $4(2n+1)=4q$, the border vanishes because $-3e+e+2e=0$, and the core is $4J+2(U_1^2+U_2^2)\otimes J_2=2qI\otimes J_2$.

For a matrix $Y$ of order $4n$ let $\Lambda(Y)$ be the matrix of order $4q$ that is $Y\otimes\bigl(\begin{smallmatrix}1&-1\\-1&1\end{smallmatrix}\bigr)$ on the four cores and zero on the borders. Then $H_0^2=4qI-2q\Lambda(I)$ and $\Lambda(Y)\Lambda(Z)=2\Lambda(YZ)$. Rows of $H_0$ are constant on each pair of core coordinates, and the columns of $\Lambda(Y)$ sum to zero there, so $H_0\Lambda(Y)=0=\Lambda(Y)H_0$.

Let $(A\mid B)$ be a Hadamard matrix of order $n$, divided into halves with $n/2$ columns each. Put $E=\operatorname{diag}(I_{n/2},-I_{n/2})$, $X=\bigl(\begin{smallmatrix}A\tr\\A\tr\end{smallmatrix}\bigr)$, $Z=(B\mid B)$ and
\[
 V=\begin{pmatrix}E&X&-EX&0\\X\tr&0&I&Z\\-X\tr E&I&0&-ZE\\0&Z\tr&-EZ\tr&E\end{pmatrix}.
\]
From $A\tr A=B\tr B=nI$, $A\tr B=0$ and $AA\tr+BB\tr=nI$ we get $XX\tr+EXX\tr E=2nI=Z\tr Z+EZ\tr ZE$, $X\tr X+ZZ\tr=2nI$, $XZ=0$ and $X\tr EX=0=ZEZ\tr$. Hence $V$ is symmetric and $V^2=(2n+1)I=qI$. Its nonzero entries are signs, and they occupy exactly the positions where the cores of $H_0$ vanish. So $H_0+\Lambda(V)$ is a symmetric matrix of signs, and its square is $4qI-2q\Lambda(I)+2\Lambda(qI)=4qI$.
\end{proof}

\section{One parameter at a time}\label{sec:assembly}

\begin{proposition}\label{prop:assembly}
Let $m=\ell nr$ be odd with $r$ a prime, $r\equiv1\pmod4$. Suppose there are
\begin{enumerate}
\item a balanced matrix of weight $\ell$ with an odd parameter $d$, and a matrix $R(2n,2d')$ with $d'$ odd;
\item a matrix $R(2\ell n,B/2)$, where $B\ge8$ is a power of two with $dd'B\le 4r$;
\item a Hadamard matrix of order $(r^2-1)/2$.
\end{enumerate}
Then for every $u=2^am$ with $a\ge1$ there is a symmetric regular Hadamard matrix of order $4u^2$.
\end{proposition}

\begin{proof}
Proposition~\ref{prop:product} gives $R(2\ell n,2dd')$, and Lemma~\ref{lem:padding} gives $R(2\ell n,2r)$. Put $t=2\ell n$ and $b=2r$, so $tb=4m$. Since $r^2\equiv1\pmod8$, Theorem~\ref{thm:propus} with $q=r^2$ gives a symmetric Hadamard matrix of order $4r^2=b^2$, and (I5) gives a regular one. Theorem~\ref{thm:transfer} produces a symmetric regular matrix of order $16m^2$, which is the case $a=1$. The matrix $J_4-2I_4$ is symmetric and regular with row sum $2$, and the tensor product with it replaces $u$ by $2u$.
\end{proof}

\section{Almost every even parameter}\label{sec:existence}

\begin{theorem}\label{thm:existence}
For every $\varepsilon>0$, all but $O_\varepsilon\bigl(X(\log\log X)^{-1+\varepsilon}\bigr)$ of the even positive integers $u\le X$ have a symmetric regular Hadamard matrix of order $4u^2$.
\end{theorem}

\begin{proof}
We may assume $\varepsilon<1$. Consider first odd $m\in[X,2X]$ and write $L=\log X$ and $T=\log L$. Let $\ell$ run over the primes with
\begin{equation}\label{eq:smallprimes}
 \exp(L^{1/10})<\ell\le\exp(L^{1/5}).
\end{equation}
For such $\ell$ let $M_\ell$ be the modulus $M$ of (I2) and (I3) at the scale $X/\ell$. Since $\log(X/\ell)=L+O(L^{1/5})$, we have $M_\ell=T^{o(1)}$ uniformly. All $M_\ell$ are powers of two, and we let $Q$ be the largest of them, so $M_\ell\mid Q$ and $Q=T^{o(1)}$.

\emph{Many correcting primes.} Fix an odd residue $a$ modulo $Q$. By the Siegel--Walfisz theorem and partial summation, the primes in \eqref{eq:smallprimes} with $\ell\equiv-a\pmod Q$ have
\[
 \mu_a=\sum\frac1\ell=(1+o(1))\frac{T}{10\,\varphi(Q)}
\]
uniformly in $a$. Consider the number of these primes dividing $m$, for $m\in[X,2X]$ with $m\equiv a\pmod Q$. By the Chinese remainder theorem its mean is $\mu_a+o(1)$ and its variance $O(\mu_a)$; the errors come from at most $\exp(2L^{1/5})$ pairs of primes. So it is at least $\mu_a/2$ for all but $O(X/(Q\mu_a))$ integers $m$ in the class. Summing over $a$, we see that all but $O(XQ/T)$ odd integers $m\in[X,2X]$ have $\gg T/Q$ prime divisors $\ell$ in \eqref{eq:smallprimes} with $\ell\equiv-m\pmod Q$.

\emph{Farrell's theorem after division by $\ell$.} For such a pair put $h=m/\ell$. Then $h\equiv-1\pmod Q$, hence modulo $M_\ell$. Apply (I3) to $h$ at the scale $X/\ell$ with $\delta=1/10$ and with $\varepsilon/2$ in place of $\varepsilon$. If $h$ is not exceptional, there is a prime $r\mid h$ with $n=h/r\equiv-1\pmod{M_\ell}$, and therefore $r\equiv1\pmod{M_\ell}$. There is also a matrix $R(2n,2d')$ with $d'\le r^{1/3}$ odd. The number of pairs $(m,\ell)$ with $\ell\mid m$ and $m/\ell$ exceptional is at most
\[
 \sum_\ell O_\varepsilon\Bigl(\frac X\ell\,T^{-1+\varepsilon/2}\Bigr)=O_\varepsilon\bigl(XT^{\varepsilon/2}\bigr).
\]
An integer $m$ with $\gg T/Q$ correcting primes, all of which fail, accounts for $\gg T/Q$ such pairs. So all but $O_\varepsilon(XQ/T+XQT^{-1+\varepsilon/2})=O_\varepsilon(XT^{-1+\varepsilon})$ odd integers $m\in[X,2X]$ have a correcting prime $\ell$ that succeeds.

\emph{The matrices.} For these $m=\ell nr$ we check the hypotheses of Proposition~\ref{prop:assembly} when $X$ is large. The modulus $M_\ell$ is divisible by $4$, so $r\equiv1\pmod4$. By (I4) there is a balanced matrix of weight $\ell$ with an odd parameter $d\le\exp(O(L^{1/5}))$. Let $B=B(X)$ be the packet order of (I1); it gives $R(2\ell n,B/2)$, since $\ell n\le4X$. As $\log r\ge(1-o(1))L^{9/10}$, we have $dB=r^{o(1)}$ and $dd'B\le r$. Finally $v=(r^2-1)/2$ is divisible by the number $g$ of (I2) at the scale $X/\ell$, because $2g\mid M_\ell\mid r-1$, and $v\le r^2\le4X/\ell$ because $r\le(X/\ell)^{1/10}$. So there is a Hadamard matrix of order $v$. Proposition~\ref{prop:assembly} gives symmetric regular matrices of order $4u^2$ for all $u=2^am$ with $a\ge1$.

\emph{Summation.} Every even $u\le X$ is $2^am$ with $a\ge1$ and $m$ odd. There are $O(\sqrt X\log X)$ of them with $m<\sqrt X$. For fixed $a$ cover the remaining range of $m$, up to $X/2^a$, by dyadic intervals. Their lower endpoints $Y$ satisfy $\log\log Y\asymp\log\log X$, so the exceptions number $O_\varepsilon(2^{-a}X(\log\log X)^{-1+\varepsilon})$. Sum over $a$.
\end{proof}

\section{Stacked products}\label{sec:stack}

For the count we use the product of Section~\ref{sec:product} many times over, with matrices that leave room for choices. Call two matrices $R(t,w)$ \emph{slot-equivalent} if they differ by permutations of the columns within labels.

Let $p$ be an odd prime and $D\ge8$ a power of two for which there is a packet of length $(p-1)/2$ and order $D$ in the sense of \cite[Section 2.1]{Young}. The window construction of \cite[Section 2.5]{Lab} on a cycle of length $p$ gives a balanced matrix $F$ of weight $p$ and order $2pD$ with real entries. It has $4p$ label sets, each the label set of exactly $D/2$ rows, and they form $2p$ complementary pairs. Each of its $2p$ labels has $D$ columns.

\begin{proposition}\label{prop:layer}
There is a constant $c_0$ such that the following holds when $p\ge c_0D\log(pD)$. Let $t$ and $w$ be even, and let $\mathcal A$ be a set of matrices $R(t,w)$, no two slot-equivalent. Put $s=(D/4-1)w$. Then there is a set of at least
\[
 |\mathcal A|^{2p(D/4-1)}\,(s!)^{2pt}
\]
matrices $R(tp,wD/2)$, no two slot-equivalent.
\end{proposition}

\begin{proof}
\emph{Two rows from each class.} We claim that one can choose two rows of $F$ from each of the $4p$ classes of rows with a common label set so that the chosen rows distinguish any two columns of $F$ and distinguish every column from zero. Two columns of $F$ have $p$ nonzero entries each, and by orthogonality they agree in exactly half of the rows where both are nonzero. So they differ in at least $2p-3p/2=p/2$ rows, and a column differs from zero in $p$ rows. Choose the two rows of each class at random, independently for different classes. If two columns differ in $h$ of the $D/2$ rows of a class, both chosen rows miss the difference with probability at most $(1-2h/D)^2\le e^{-4h/D}$. Hence a given pair is not distinguished with probability at most $e^{-2p/D}$. There are at most $(2pD+1)^2$ pairs, and the claim follows if $c_0$ is large.

\emph{The family.} For each complementary pair of label sets take $D/4$ matrices from $\mathcal A$. One of them, the reserved one, is always the same fixed member of $\mathcal A$; the others are arbitrary. Let $P$ be the direct sum of these $2p\cdot D/4$ matrices, with common labels. Group the $t$ labels into $t/2$ pairs, and let $Q$ be the direct sum, over the pairs, of $w/2$ copies of $F$. Both $P$ and $Q$ have order $tpwD/2$.

Fix a pair of labels $\{a,a'\}$ and a complementary pair of label sets $\{T,T^c\}$. The columns of $P$ in the summands belonging to $\{T,T^c\}$ with label $a$ are $(D/4)w$ in number, and so are the rows of $Q$ in the part belonging to $\{a,a'\}$ with label set $T$. We match these columns with these rows by a bijection, and do the same for $a'$ and $T^c$. The chosen rows with label set $T$ number $2\cdot w/2=w$. We match them with the $w$ columns of the reserved summand by a bijection fixed once and for all. The other $s$ columns may be matched with the other $s$ rows in any of $s!$ ways. There are $2p\cdot t/2\cdot2=2pt$ such choices, and they are independent. Let $\Pi$ be the permutation matrix describing all the matchings, and put $Y=P\Pi Q$.

As in Proposition~\ref{prop:product}, a row of $P$ selects from each part of $Q$ two rows with complementary label sets, so $Y$ is a matrix $R(tp,wD/2)$.

\emph{Recovery.} Suppose $Y$ is given up to a permutation of its columns. Consider the rows of $Y$ that come from the reserved summands. The corresponding submatrix of $Y$ is a fixed invertible matrix times the submatrix of $Q$ formed by the chosen rows. Columns in different copies of $F$ have chosen entries in disjoint sets of rows and are not zero there, and columns in the same copy are distinguished by the choice. So the columns of this submatrix are distinct, and they are the same for the whole family. This determines the order of the columns of $Y$. Now $P\Pi=YQ\tr/p$ is known. Each of its columns is supported in the rows of one summand of $P$, and the index of the column, a row of $Q$, tells the label. So every summand of $P$ is known up to slot-equivalence, hence exactly, by the hypothesis on $\mathcal A$. Since $P$ is invertible, $\Pi$ is known too. Different choices therefore give matrices that are not slot-equivalent, and the number of choices is as stated.
\end{proof}

For a nonempty set $\mathcal A$ of matrices $R(t,w)$ write $\eta(\mathcal A)=\log|\mathcal A|/(tw)$. Since $\log s!\ge s(\log s-1)$ and $s\ge w$, the new set $\mathcal A'$ satisfies
\begin{equation}\label{eq:entropy}
 \eta(\mathcal A')\ge(1-4/D)\bigl(\eta(\mathcal A)+\log w-1\bigr).
\end{equation}

\section{The count}\label{sec:count}

\begin{proposition}\label{prop:transfercount}
In Theorem~\ref{thm:transfer} let $S$, $K$ and $\sigma$ be fixed, and let $W_1,\dots,W_N$ range independently over a set $\mathcal A$ of matrices $R(t,b)$, no two slot-equivalent. With $V=N^2$, the symmetric regular matrices obtained lie in at least
\[
 |\mathcal A|^N\,2^{-2V}\,(2^VV!)^{-2}
\]
classes under independent signed permutations of rows and columns.
\end{proposition}

\begin{proof}
We first recover the $W_i$ from the matrix $M$ of \eqref{eq:block}, before the conjugation. Fix $i=(c,v)$ and a label $a$, and put the blocks $M_{ih}$, $h=(a,u)$, side by side. The result is $W_i^{(a)}$ times a matrix with $b$ rows, namely the $b$ rows of $K_{ca}$ with first slot $v$ times the block diagonal matrix with blocks $(W_{(a,u)}^{(c)})\tr$. The first factor has rank $b$, being formed by rows of a Hadamard matrix, and the second has full row rank because $(W_h^{(c)})\tr W_h^{(c)}=tI$. So the column space of the blocks is that of $W_i^{(a)}$. The $b$ columns of $W_i^{(a)}$ have disjoint nonempty supports. Therefore the nonzero vectors of minimal support in this space are exactly the multiples of these columns, and the space determines the columns up to order and sign.

There are $N$ columns in each of the $N$ matrices $W_i$. Once their signs are fixed, each $W_i$ is known up to slot-equivalence, hence exactly. So at most $2^{N^2}$ choices of $(W_1,\dots,W_N)$ give the same $M$. The conjugation by $\Delta$ identifies at most $2^{N^2}$ different matrices $M$. Finally, an equivalence class has at most $(2^VV!)^2$ members.
\end{proof}

For the next theorem we need many small primes dividing $n$ and a prime $r$ that is nearly as large as a power of $X$. Farrell's argument gives the latter on a narrower range of primes, at the price of a larger exceptional set.

\begin{proposition}[after {\cite[Theorem 1]{Farrell}}]\label{prop:narrow}
Write $L=\log X$, $T=\log L$ and $U=\log T$. For every $\varepsilon>0$, all but $O_\varepsilon(XU^{-1/2+\varepsilon})$ odd integers $h\in[X,2X]$ have a prime divisor $r$ with
\[
 \exp\bigl(Le^{-\sqrt U}\bigr)\le r\le X^{1/10}
\]
such that $n=h/r\equiv-1\pmod M$ and $R(2n,2d')$ exists for some odd $d'\le r^{1/3}$. Here $M$ is the modulus of (I2), and $M=U^{o(1)}$.
\end{proposition}

The proof is given in Appendix~\ref{app:narrow}.

\begin{theorem}\label{thm:count}
Write $V=4u^2$, and let $\mathcal H(V)$ be the number of symmetric regular Hadamard matrices of order $V$ up to independent signed permutations of rows and columns. There is a constant $c>0$ such that for every $\varepsilon>0$
\begin{equation}\label{eq:count}
 \log\mathcal H(V)\ge c\,V\log V\,\log\log V\,\exp\bigl(-\sqrt{\log\log\log V}\bigr)
\end{equation}
for all but $O_\varepsilon\bigl(X(\log\log\log X)^{-1/2+\varepsilon}\bigr)$ of the even positive integers $u\le X$. In particular, for every fixed $C$, almost every even $u$ has $\mathcal H(V)\ge\exp(C\,V\log V)$.
\end{theorem}

\begin{proof}
Let $m\in[X,2X]$ be odd, $0<\varepsilon<1/2$, and use $L,T,U$ as above.

\emph{The factorization.} Repeat the first two steps of the proof of Theorem~\ref{thm:existence} with Proposition~\ref{prop:narrow} in place of (I3). Now $Q=U^{o(1)}$. There are $O_\varepsilon(XTU^{-1/2+\varepsilon/2})$ failing pairs, and all but $O_\varepsilon(XU^{-1/2+\varepsilon})$ integers $m$ have a factorization $m=\ell nr$ as before, with
\begin{equation}\label{eq:bigr}
 \log r\ge(1-o(1))\,L\,e^{-\sqrt U},\qquad r\le X^{1/10}.
\end{equation}
The number of distinct primes in the range \eqref{eq:smallprimes} that divide $m$ has mean $T/10+O(1)$ and variance $O(T)$. Hence outside a further set of $O(X/T)$ integers, $n$ has at least $k=\lfloor T/20\rfloor$ distinct prime divisors $p_1,\dots,p_k$ in this range, $\ell$ and $r$ having been removed.

\emph{A large family of labelled matrices.} Put $t=2\ell n$, $b=2r$ and $N=tb=4m$. Let $B$ be the packet order of (I1); then $B=U^{o(1)}$. As in Lemma~\ref{lem:padding} write $b=2i\,dd'+jB/2$ with $0\le i<B/4$ and $j\ge0$, where $R(t,2dd')$ and $R(t,B/2)$ exist. Since $dd'B=o(r)$, we have $jB/2=(1-o(1))b$. Let $D$ be the power of two in $[T^3,2T^3)$. For large $X$ it is a multiple of $B$, so by (I1) and direct sums there are packets of order $D$ of every length up to $4X$. Put $\kappa=(D/2)^k$. Then $\log\kappa=O(T\log T)=o(\log r)$.

Start with the single matrix that is the direct sum of $\lfloor j/\kappa\rfloor$ copies of $R(t/(p_1\cdots p_k),B/2)$. Its width $w_0$ is even and $\log w_0=(1-o(1))\log r$. Apply Proposition~\ref{prop:layer} successively with $p=p_1,\dots,p_k$; its hypothesis holds because $p_i>\exp(L^{1/10})$. We obtain a set of matrices $R(t,\kappa w_0)$, no two slot-equivalent. By \eqref{eq:entropy}, and since widths increase, the logarithm of its size divided by the order $t\kappa w_0$ is at least
\[
 (1-4/D)^k\,k\,(\log w_0-1)=(1-o(1))\,k\log r .
\]
The width $\kappa w_0$ differs from $jB/2$ by less than $\kappa B/2=o(b)$. Fill up to the width $b$ by fixed direct summands $R(t,B/2)$ and $R(t,2dd')$. The result is a set $\mathcal A$ of matrices $R(t,b)$, no two slot-equivalent, because the variable columns are recognized by their rows. Since $t\kappa w_0=(1-o(1))N$,
\begin{equation}\label{eq:family}
 \log|\mathcal A|\ge(1-o(1))\,N\,k\log r .
\end{equation}

\emph{The case $u=2m$.} The matrices $S$ and $K$ of order $b^2$ exist as in the proof of Theorem~\ref{thm:existence}. By Proposition~\ref{prop:transfercount} and \eqref{eq:family}, with $V=N^2=16m^2$,
\[
 \log\mathcal H(V)\ge N\log|\mathcal A|-O(V\log V)\ge(1-o(1))\,V\,k\log r-O(V\log V).
\]
By \eqref{eq:bigr} the quotient $k\log r/\log V$ is at least $(1/40-o(1))\,Te^{-\sqrt U}$, which tends to infinity. As $\log\log V=T+O(1)$ and $\log\log\log V=U+o(1)$, this is \eqref{eq:count}.

\emph{The case $u=2^am$, $a\ge1$.} Put $f=2^{a-1}$. Replace $\mathcal A$ by the set of direct sums of $f$ independent members of $\mathcal A$, with common labels. These are matrices $R(t,fb)$, no two slot-equivalent, and the logarithm of their number is $f\log|\mathcal A|$. Replace $S$ and $K$ by their tensor products with $a-1$ copies of $J_4-2I_4$, which are symmetric and regular, respectively, of order $(fb)^2$. The argument above applies with $fN$ for $N$ and $4u^2$ for $V$, provided $m\ge\sqrt u$; then $\log u\asymp\log m$, and the iterated logarithms change by $O(1)$. The exceptional sets are summed as in the proof of Theorem~\ref{thm:existence}.
\end{proof}

\section{Comparison with Muzychuk's construction}\label{sec:muzychuk}

We record what Muzychuk's construction gives, since it is the natural comparison for Theorem~\ref{thm:count}. This section follows the check in the release's review record.

\begin{proposition}[after {\cite[Proposition 3.5]{Muzychuk07}}]\label{prop:muzychuk}
Let $t$ be the order of a Hadamard matrix and $V=t^2$. There are at least $\exp(\frac12V\log V-O(V))$ symmetric regular Hadamard matrices of order $V$, pairwise inequivalent under independent signed permutations of rows and columns. The implied constant is absolute.
\end{proposition}

\begin{proof}[Sketch]
For $t=1,2$ the matrices $[1]$ and $J_4-2I_4$ suffice, after enlarging the implied constant. Assume from now on that $4\mid t$.

Normalize a Hadamard matrix of order $t$ so that its first row is all ones. Each other row splits the $t$ columns into two blocks of size $t/2$, a parallel class, and the $t-1$ classes form an affine design $\mathcal B$. Take $t$ disjoint copies $\Omega_1,\dots,\Omega_t$ of the columns. For every pair $i<j$ choose a class of $\Omega_i$ and a class of $\Omega_j$, with each class of each copy used exactly once, and a bijection between the two blocks of the chosen classes; join every point of a block to every point of the matched block. This is Muzychuk's construction with $s=1$ \cite[Theorem 3.2, series S1.2]{Muzychuk07}, and it gives strongly regular graphs with parameters $(t^2,t(t-1)/2,t(t-2)/4,t(t-2)/4)$. After the classes of $\Omega_1$ are fixed there are $((t-1)!)^{t-1}2^{t(t-1)/2}$ choices. Muzychuk's argument \cite[Proposition 3.5]{Muzychuk07} bounds the number of choices giving isomorphic graphs by $V^t\,|\mathrm{Aut}\,\mathcal B|^{t-1}$. (Two statements in its proof need small corrections: the common neighbourhood of a block of $\Omega_1$ is the matched block alone, and the blocks of $\Omega_i$ are the sets $N(x)\cap\Omega_i$ with $x\notin\Omega_i$.)

There is a set of at most $h=\lceil2\log_2(2t)\rceil$ rows of a Hadamard matrix of order $t$ that distinguishes all $2t$ signed columns, as follows by independent uniform sampling with replacement, because two distinct signed columns agree in at most $t/2$ rows. Applied to the transpose this gives at most $h$ points whose images determine an automorphism of $\mathcal B$, so $|\mathrm{Aut}\,\mathcal B|\le t^{h}=\exp(O(\log^2t))$. The number of isomorphism classes of graphs is therefore at least $\exp(t^2\log t-O(t^2))=\exp(\frac12V\log V-O(V))$.

The map $A\mapsto J-2A$ turns these graphs into symmetric regular Hadamard matrices with constant diagonal. If $H'=PHQ\tr$ is symmetric and equivalent to $H$, then $R=Q\tr P$ satisfies $RHR=H$, and the same separating rows show that there are at most $(2V)^{\lceil2\log_2(2V)\rceil}$ such $R$. For each $R$, the matrix $H'$ is a relabelling of $D(HR)D$ with $D$ diagonal of signs. So an equivalence class contains at most $2^{V}(2V)^{O(\log V)}$ of the graphs, which costs only $O(V)$ in the exponent.
\end{proof}

For a fixed normalized design $\mathcal B$, the whole family above has at most $((t-1)!)^t2^{\binom t2}=\exp(\frac12V\log V+O(V))$ members. A choice of normalizing row in each copy introduces at most $t^t$ further choices, which are absorbed in $O(V)$. So for a fixed input a better isomorphism estimate cannot raise the exponent beyond $\frac12V\log V+O(V)$. We claim no upper bound over all input Hadamard matrices. Theorem~\ref{thm:count} gives $\log\mathcal H(V)>C\,V\log V$ for almost every even $u$, for each fixed $C$. At $u\equiv2\pmod4$ the construction needs a Hadamard matrix of order $t=2u\equiv4\pmod8$. Meisner \cite[Theorem 3]{Meisner92} counts inequivalent regular Hadamard matrices from a recursive construction; his bound is far smaller.

\appendix
\section{Balanced matrices with real entries}\label{app:balanced}

This appendix proves (I4). The argument is that of \cite[Sections 2.2--2.5 and 4.1]{Lab}, with real entries throughout, an explicit exponent, and an elementary packet in place of a stronger one.

\begin{theorem}[{\cite[Lemma 4.1]{Lab}}]\label{thm:balanced}
For every sufficiently large odd $\ell$ there is a real balanced matrix of weight $\ell$ with an odd parameter $d=O(\ell^{13})$.
\end{theorem}

For a weighing matrix with labels that are distinct within each row, the \emph{row list} is the function counting, for each set of labels, the rows with that label set. We write row lists as integral combinations of basis vectors $e_S$. The plan is to start from a matrix with $4d_0$ rows per label translate, $d_0$ odd, whose row list is not balanced, and to correct it by adding matrices of even parameter.

\subsection{Trades}

Let $\Omega$ be a set of $m$ points and $k\ge3$, $m\ge k+3$. We consider integral combinations $L=\sum_SL(S)e_S$ over the $k$-subsets of $\Omega$. The \emph{total} is $\sum_SL(S)$, and the \emph{point count} and \emph{pair count} at a point or a pair are the sums of $L(S)$ over the sets $S$ containing it. For disjoint ordered pairs $(x_i,y_i)$, $1\le i\le j$, and a $(k-j)$-set $R$ disjoint from them, let
\[
 T_j(R)=\sum_{I\subseteq\{1,\dots,j\}}(-1)^{|I|}e_{R\cup\{y_i:i\in I\}\cup\{x_i:i\notin I\}} .
\]
Exchanging $x_i$ and $y_i$ changes the sign.

\begin{lemma}[{\cite[Lemma 2.2]{Lab}, after \cite[Lemma 5.1]{Young}}]\label{lem:trades}
Suppose $L$ has total zero and all point counts zero, and put $h=\sum_S|L(S)|$. Then $L$ is a sum of $O(k^2h)$ signed $T_2$. If moreover all pair counts are even, $L$ is a sum of $O(k^3h)$ signed $T_3$ and $O(k^5h)$ signed $2T_2$.
\end{lemma}

\begin{proof}
Fix a $k$-set $Q$ and write $L=\sum_SL(S)(e_S-e_Q)$. Going from $Q$ to $S$ by exchanging one point at a time, we write each difference as a sum of at most $k$ terms $e_{X\cup a}-e_{X\cup b}$ with $a\notin Q$, $b\in Q$ and $a,b\notin X$. Changing $X$ one point at a time into $Q\setminus b$ alters such a term by a signed $T_2$ at each of at most $k$ steps. What remains is $\sum_{a\notin Q,b\in Q}\mu_{ab}(e_{(Q\setminus b)\cup a}-e_Q)$, and the point counts show that the matrix $(\mu_{ab})$ has zero row and column sums. Fix one row and one column. Subtracting, for every other entry, its multiple of the rectangle that it spans with the fixed row and column leaves the zero matrix, and each rectangle is a signed $T_2$. This proves the first claim.

For the second claim we work modulo two and modulo the span of the $T_3$. Changing one point of $R$ in $T_2(R)$ alters it by a signed $T_3$. So $T_2(R)$ depends only on its two pairs, and we write it $[ab\,|\,cd]$. For distinct letters,
\[
 [ab\,|\,cd]=[ax\,|\,cd]+[xb\,|\,cd],\qquad [ab\,|\,cd]+[ac\,|\,bd]+[ad\,|\,bc]=0;
\]
both follow by expanding with a common set $R$ avoiding the letters, which exists because $m\ge k+3$. Fix two points $1$ and $2$. With the first relation we bring each of them into every symbol, splitting a pair that does not contain the other. If $1$ and $2$ are in the same pair, the second relation separates them. So each $T_2$ is a sum of a bounded number of symbols $[1a\,|\,2b]$ with $a,b\notin\{1,2\}$ distinct. The odd pair counts of $[1a\,|\,2b]$ are at $12$, $1b$, $2a$ and $ab$. Since all pair counts of $L$ are even, the symbols $[1a\,|\,2b]$ and $[1b\,|\,2a]$ occur with the same parity, by inspection of the pair $ab$. Their sum is $[12\,|\,ab]$. The pairs $ab$ that occur form a graph in which every degree is even, by inspection of the pairs $1a$. Decompose it into cycles. By the first relation the symbols $[12\,|\,ab]$ of a triangle add up to zero, hence so do those of a cycle.

We used $O(k^2h)$ relations and changes of the set $R$ of a symbol, and each costs $O(k)$ signed $T_3$. After subtracting $O(k^3h)$ signed $T_3$ from $L$, all coefficients are even. The remainder still has zero total and zero point counts, and the sum of its absolute values is $O(k^3h)$. Apply the first claim to half of it.
\end{proof}

\subsection{A matrix with an odd parameter}

For $b\ge1$ let $f(b)=\prod_{p^e\| b}(p^{2e}+p^e+1)$. There is a symmetric weighing matrix $D_b$ of odd order $f(b)$ and weight $b^2$ \cite{WW75}; here $f(1)=1$ and $D_1=[1]$. For a prime power $b$, consider the group $\mathbb F_{b^3}^\times/\mathbb F_b^\times$, written additively, as the set of points of the projective plane over $\mathbb F_b$, and a line $T$ as an element of its integral group ring. A translation other than the identity fixes no line, because its representative generates $\mathbb F_{b^3}$ over $\mathbb F_b$. Two distinct lines meet in one point, so with $T^*$ the image of $T$ under $x\mapsto-x$ and $J$ the sum of all elements we have $TT^*=b+J$. Differences of distinct elements of $T$ are therefore distinct, which implies that an element is a sum of two points of $T$ in at most one way up to order. So $U=T^2-J$ has coefficients in $\{0,1,-1\}$, and $UU^*=(b+J)^2-2(b+1)^2J+(b^2+b+1)J=b^2$. The matrix $(U_{x+y})_{x,y}$ is the required one. For general $b$ take tensor products.

\begin{lemma}\label{lem:foursquares}
Every sufficiently large odd $\ell$ is a sum $v_1^2+v_2^2+v_3^2+v_4^2$ of squares of positive integers with $f(v_i)<\ell/2$ for all $i$.
\end{lemma}

\begin{proof}
Put $y=\frac1{100}\log\ell$ and $Q_1=27\prod_{5\le p\le y}p$, so $Q_1\le\ell^{0.03}$ for large $\ell$. We use Sardari's theorem \cite[Theorem 1.2]{Sardari}: for the form $x_1^2+x_2^2+x_3^2+x_4^2$ and an odd level $\ell$, there is an integral solution in a prescribed residue class modulo $Q_1$ with $(v_i)/\sqrt\ell$ in a prescribed ball of radius $\rho$ on the unit sphere, provided that the class is compatible with local solutions at all primes and $\ell\ge c(Q_1/\rho)^{7}$. We take the ball of radius $1/200$ about $(\frac12,\frac12,\frac12,\frac12)$, which gives $0.49<v_i/\sqrt\ell<0.51$. The size condition holds for large $\ell$.

We choose the class as follows. Let $p\ge5$, and let $A$ be the set of the $(p-1)/2$ nonzero squares modulo $p$. Two different translates of $A$ are distinct, so $|A+A|\ge(p+1)/2$, and $A+A$ meets $\ell-(A+A)$. So there is a solution modulo $p$ with four nonzero coordinates, and it lifts to the $p$-adic integers. For $p=3$ take $j\in\{1,2,3\}$ with $j\equiv\ell\pmod3$, start from $j$ ones and $4-j$ zeros, and lift the first coordinate, keeping the others. Modulo $27$ every coordinate is then a unit or zero. At $2$, every odd class modulo $8$ is a sum of four squares one of which is odd, and the odd coordinate lifts.

With this choice no $v_i$ is divisible by a prime $p$ with $5\le p\le y$, and $v_i$ is prime to $3$ or divisible by $27$. Since $f(v)/v^2=\prod_{p^e\|v}(1+p^{-e}+p^{-2e})$ and $v_i$ has at most $\log\ell/\log y$ prime factors above $y$,
\[
 \frac{f(v_i)}{v_i^2}\le\frac74\Bigl(1+\frac1{27}+\frac1{27^2}\Bigr)\exp\Bigl(\frac{2\log\ell}{y\log y}\Bigr)<1.9
\]
for large $\ell$, and $1.9\cdot0.51^2<1/2$.
\end{proof}

Take $v_1,\dots,v_4$ as in the lemma, $f_i=f(v_i)$, $d_0=f_1f_2f_3f_4$ and $\phi=\max_if_i$. Let $A_i$ be the matrix of order $d_0$ acting as $D_{v_i}$ on the $i$-th tensor coordinate and trivially on the others. These are commuting symmetric matrices with $A_i^2=v_i^2I$, so
\[
 \begin{pmatrix}A_1&A_2&A_3&A_4\\-A_2&A_1&A_4&-A_3\\-A_3&-A_4&A_1&A_2\\-A_4&A_3&-A_2&A_1\end{pmatrix}
\]
is a weighing matrix of weight $\ell$ and order $4d_0$. For a column with coordinates $(z_1,\dots,z_4)$, $0\le z_i<f_i$, let $j\in[0,\phi)$ be the residue of $z_1+z_2+z_3+z_4$ modulo $\phi$. In the four block columns give it the labels $2j$, $2(j+\phi)$, $2j+1$ and $2(j+\phi)+1$ in $\mathbb Z/2\ell$. Since $2\phi<\ell$, different block columns use different labels. In one block, only one coordinate $z_i$ varies along the support of a row, and its possible values lie in $\{0,\ldots,f_i-1\}$, an interval of length at most $\phi$, on which reduction modulo $\phi$ is injective, so the labels are distinct there too. Hence the $\ell$ labels in each row are distinct.

Take the direct sum of the $\ell$ copies obtained by adding even numbers to the labels. It has order $4\ell d_0$, every label occurs on $2d_0$ columns, and every label is seen by $2\ell d_0$ rows. Two distinct columns of a weighing matrix meet in an even number of rows, so every pair of labels is seen by an even number of rows. Let $L_0$ be the row list, $S$ an $\ell$-set of labels, and $L_1=2\ell d_0(e_S+e_{S^c})$. Then $L_1-L_0$ has total zero, point counts zero and even pair counts. By Lemma~\ref{lem:trades}, with $k=\ell$, $m=2\ell$ and $h=O(\ell d_0)=O(\ell^5)$,
\begin{equation}\label{eq:corrections}
 L_1=L_0+\text{a sum of }O(\ell^8)\text{ signed }T_3\text{ and }O(\ell^{10})\text{ signed }2T_2.
\end{equation}

\subsection{Matrices that produce the corrections}

Put $k=(\ell-1)/2$. We need a packet of length $k$, that is, a polynomial $P(z)=\sum_{i<k}P_iz^i$ with real matrix coefficients of order $G$ and $P(z)P(z^{-1})\tr=2kI$, such that, for some division of the rows and of the columns into two colour classes of equal size, each of the four colour blocks of each $P_i$ is a signed permutation matrix. Kolpakov's operations \cite{Kolpakov} produce from a packet of length $a$ and order $G$ packets of length $2a$ and order $G$ and of length $2a+1$ and order $4G$; see \cite[Section 2.1]{Lab} for the formulas. Starting from $\bigl(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\bigr)$, of length one, and reading the binary digits of $k$, we obtain a packet of length $k$ whose order $G$ is a power of two and $O(k^2)$. Direct sums make $G\ge8$.

Let $Z$ be the cyclic shift of order $\ell$, with the row $x$ meeting the column $x+1$, and put
\[
 \mathcal R=\sum_{i=0}^{k-1}Z^{i+1}\otimes P_i,\qquad F_0=\begin{pmatrix}I&\mathcal R\\\mathcal R\tr&-I\end{pmatrix}.
\]
This is a symmetric weighing matrix of weight $2k+1=\ell$ and order $2\ell G$. Its columns have a position in $\mathbb Z/\ell$; label them by the position and the sum modulo two of the colour and the index of the block. Then there are $2\ell$ labels. The row of the upper half at position $x$ sees one label at $x$ and both labels at $x+1,\dots,x+k$. The row of the lower half at $x$ sees one label at $x$ and both labels at $x-1,\dots,x-k$. Every label set of this kind occurs $G/2$ times. The complement of the first kind is one label at $x$ and both labels at $x-1,\dots,x-k$, because $\ell=2k+1$; so $F_0$ is balanced with the even parameter $G/2$.

Let $k\ge3$. Choose a column $y_0$ of the right half at position $3$ and columns $y_1,y_2$ of the left half at positions $0$ and $1$ that have a nonzero entry in the lower row indexed by $y_0$. The columns $y_0$ and $y_1$ meet in exactly two rows, the lower row indexed by $y_0$ and the upper row indexed by $y_1$. The column $y_2$ has a zero in the second of these. So the three columns meet in exactly one row.

Columns of the right half at position $x$ meet only rows that see no label at $x+k$, and columns of the left half at $x$ meet only rows that see no label at $x+k+1$. We may therefore give $y_0,y_1,y_2$, independently, new labels at the positions $k+3$, $k+1$ and $k+2$, and the labels in every row remain distinct. For $k\ge3$ these positions are different from each other and from $0,1,3$. Let $F_I$ be the matrix in which the columns in $I\subseteq\{y_0,y_1,y_2\}$ have their new labels, and $L_I$ its row list. Thus $F_\emptyset=F_0$, and its row list $L_\emptyset$ is not the list $L_0$ above. In $\sum_I(-1)^{|I|}L_I$ a row that misses one of the three columns cancels, and the remaining row gives a $T_3$. In the same way the sum over $I\subseteq\{y_0,y_1\}$ gives $T_2(R)+T_2(R')$ with the same ordered pairs, and this is $2T_2(R)$ up to at most $\ell$ signed $T_3$. After a permutation of the labels we obtain any prescribed $T_3$ or $2T_2$. By \eqref{eq:corrections}, $L_1-L_0$ is a sum of $O(\ell^{11})$ lists $\pm\gamma L_I$, where $\gamma$ is a permutation of the labels.

\subsection{Negative corrections}

Direct sums realize every nonzero nonnegative integral combination of the row lists considered here. We must eliminate the negative terms in the present representation. Let $\Gamma$ be the group of order $8$ generated by the three transpositions that exchange the old and the new label of $y_0,y_1,y_2$. A row of $F_I$ differs from the same row of $F_0$ by the transpositions of the columns in $I$ that it meets, because it did not see the new label before. So, row by row, $\sum_{\gamma\in\Gamma}\gamma L_I=\sum_{\gamma\in\Gamma}\gamma L_\emptyset$. Call this list $\Sigma$. It is invariant under complementation, since $L_\emptyset$ is and permutations commute with complementation. Now
\[
 -L_I=\Bigl(L_I+2\sum_{1\ne\gamma\in\Gamma}\gamma L_I\Bigr)-2\Sigma .
\]
The bracket is the row list of a direct sum of $15$ relabelled copies of $F_I$.

In the representation of $L_1-L_0$, replace every term $-\gamma L_I$ by the corresponding bracket. The result is that $L_0$ plus the row lists of $O(\ell^{11})$ relabelled matrices $F_I$ equals $L_1$ plus a sum of lists $2\gamma\Sigma$. The right side is invariant under complementation, and all its coefficients are even. The left side is the row list of a direct sum $F$. Its order is $4\ell d$ with $d=d_0+\tau G/2$, where $\tau=O(\ell^{11})$ is the number of added matrices. Since $d_0$ is odd and $G/2$ is even, $d$ is odd, and $d=O(\ell^4+\ell^{11}\ell^2)=O(\ell^{13})$.

It remains to count the columns of each label in $F$. Complementary sets occur equally often, so a label is seen by half of the $4\ell d$ rows. Each column has $\ell$ nonzero entries and no row sees a label twice, so the label has $2\ell d/\ell=2d$ columns. This proves Theorem~\ref{thm:balanced}.\qed

\begin{remark}
The only deep input in this appendix is Sardari's theorem. If $\ell$ has a representation as in Lemma~\ref{lem:foursquares}, as $31=3^2+3^2+3^2+2^2$ with $f(3)=13$ and $f(2)=7$ does, the rest of the proof applies to it as soon as $\ell\ge7$.
\end{remark}

\section{Farrell's theorem on a shorter range}\label{app:narrow}

We prove Proposition~\ref{prop:narrow}. The argument is that of \cite[Section 3]{Farrell}, which in turn adapts \cite[Sections 8--11]{Young}. Only the set of primes $r$ changes, and with it the final count. We use the notation of \cite[Section 3]{Farrell} for the functions $F_R$, $f_R$, $g_R$ and $S_Z$, and recall what is needed.

\emph{The modulus.} By (I1), $\log B=O(11^{\log^*X})$, and $11^{\log^*X}$ is smaller than any fixed iterate of the logarithm. So $\log B=o(\log\log U)$, hence $B=o(\log U)$, and $M=128\cdot16^{18B}=2^{7+72B}=U^{o(1)}$.

\emph{What is used from \cite{Farrell}.} For a power of two $R$ in the range
\begin{equation}\label{eq:scales}
 \exp\bigl(Le^{-\sqrt U}\bigr)\le R,\qquad 2R\le X^{1/10},
\end{equation}
put $N_R=X/R$. For large $X$ all these $R$ lie in Farrell's range with $\delta=1/10$, because $Le^{-\sqrt U}\ge L^{9/10}$. For each of them Farrell defines a nonnegative weight $F_R$ on the integers. If $F_R(n)>0$, $n\equiv-1\pmod M$ and $N_R/2\le n\le2N_R$, then $R(2n,2d')$ exists for some odd $d'\le R^{1/3}$ \cite[Lemma 2 and Section 3]{Farrell}. He also defines functions $f_R$ and $S_Z$, with $Z=L^{C}$ for a fixed $C$, and $g_R=f_R-S_Z$ on $n\equiv-1\pmod M$, $g_R=0$ elsewhere, with the following properties, uniformly in $R$.
\begin{itemize}
\item[(a)] For every fixed $A$, $\sum|F_R(n)-f_R(n)|^2\ll_AN_RL^{-A}$ over $n\in[N_R/2,2N_R]$ with $n\equiv-1\pmod M$ \cite[Lemma 3]{Farrell}.
\item[(b)] If $e=1$ or $e$ is a prime with $Z<e\le X^{1/10}$, and $K\asymp X/(Re)$, then $\sum_{K\le k\le2K}|g_R(ek)|^2\ll K$ \cite[Lemma 5]{Farrell}.
\item[(c)] Let $P_R(a)$ be the set of primes $r\in(R,2R]$ with $r\equiv a\pmod M$, $a$ odd. If $S\ge R^{300}$, $s\in(S,2S]$ is a prime and $K=X/(RS)$, then
\[
 \sum_{K/4\le k\le2K}\Bigl|\sum_{r\in P_R(a),\;X\le rsk\le2X}g_S(rk)\Bigr|^2\ll KR^2L^{-12}
\]
uniformly in $a$ \cite[Lemma 6]{Farrell}.
\item[(d)] $S_Z(rn)=S_Z(n)$ for primes $r>Z$. For every fixed $j$ and $0<\eta<1$, the number of $m\le2X$ with $S_Z(m)<\eta$ is $O_j(X\eta^j+XZ^{-1/2}\eta^{-1})$ \cite[(6) and the preceding paragraph]{Farrell}.
\end{itemize}

\begin{proof}[Proof of Proposition~\ref{prop:narrow}]
Let $0<\varepsilon<1$. Fix an odd residue $b$ modulo $M$ and put $a=-b$. If $m\equiv b\pmod M$ and $r\in P_R(a)$ divides $m$, then $m/r\equiv-1\pmod M$. Sums over $R$ are over the powers of two in \eqref{eq:scales}. By the Siegel--Walfisz theorem and partial summation,
\[
 \mu=\sum_R\sum_{r\in P_R(a)}\frac1r=\frac{\sqrt U+O(1)}{\varphi(M)},
\]
because the logarithms of the logarithms of the endpoints are $T-\sqrt U+o(1)$ and $T-\log10+o(1)$. The number of primes $r\in\bigcup_RP_R(a)$ that divide a random integer $m\in[X,2X]$ has mean $\mu+o(1)$ and variance $O(\mu)$, since there are at most $X^{1/5}$ pairs of primes to consider. So it is at least $\mu/2$ outside a set of $O(X/\mu)$ integers.

\emph{The second moment.} We claim that
\begin{equation}\label{eq:second}
 \sum_{X\le m\le2X}\Bigl|\sum_R\sum_{r\in P_R(a),\,r\mid m}g_R(m/r)\Bigr|^2\ll X\mu .
\end{equation}
Expand the square. The terms with equal primes contribute $O(X\mu)$ by (b) with $e=1$. Consider distinct primes $r\in P_R(a)$, $s\in P_S(a)$ with $R\le S$, and write $m=rsk$. If $S<R^{300}$, the Cauchy--Schwarz inequality and (b) with $e=s$ and $e=r$ bound the contribution of the pair by $O(X/(rs))$. The sum of $1/s$ over the primes from $R$ to $2R^{300}$ is bounded, so these pairs contribute $O(X\mu)$. If $S\ge R^{300}$, fix $s$ and put $K=X/(RS)$. The contribution is
\[
 \sum_{K/4\le k\le2K}g_R(sk)\sum_{r\in P_R(a),\;X\le rsk\le2X}g_S(rk)=O\bigl(K^{1/2}\cdot K^{1/2}RL^{-6}\bigr)
\]
by the Cauchy--Schwarz inequality, (b) and (c). It is important here that the signs of the inner sum are kept and that $P_R(a)$ is a full dyadic range. Summing over at most $2S$ primes $s$ and $O(L^2)$ pairs $(R,S)$, we get $O(XL^{-4})$. This proves \eqref{eq:second}.

\emph{The replacement error.} By (a) with $A=8$ and the Cauchy--Schwarz inequality,
\begin{equation}\label{eq:replace}
 \sum_{\substack{X\le m\le2X\\ m\equiv b\,(M)}}\;\sum_R\sum_{r\in P_R(a),\,r\mid m}|F_R(m/r)-f_R(m/r)|\ll X\mu L^{-4}.
\end{equation}

\emph{Conclusion.} Put $\eta=U^{-\varepsilon/8}$. By (d) with $j$ large, $S_Z(m)\ge\eta$ outside $O_\varepsilon(XU^{-2})$ integers, a set that does not depend on $b$. By \eqref{eq:second}, the sum of the $g_R(m/r)$ has absolute value at most $\eta\mu/8$ outside $O(X/(\eta^2\mu))$ integers. By \eqref{eq:replace}, the sum of the $|F_R(m/r)-f_R(m/r)|$ is at most $\eta\mu/8$ outside $O(XL^{-4}/\eta)$ integers. If $m\equiv b\pmod M$ lies in none of these sets and has at least $\mu/2$ prime divisors $r\in\bigcup_RP_R(a)$, then
\[
 \sum_R\sum_{r\in P_R(a),\,r\mid m}F_R(m/r)\ge\frac{\eta\mu}2-\frac{\eta\mu}8-\frac{\eta\mu}8>0 .
\]
So $F_R(m/r)>0$ for some $r$, which is what we need. Summing the exceptional sets over the $M/2$ odd residues $b$, we obtain at most
\[
 O_\varepsilon\bigl(XU^{-2}+XM^2U^{-1/2+\varepsilon/4}+XML^{-4}U^{\varepsilon/8}\bigr)=O_\varepsilon\bigl(XU^{-1/2+\varepsilon/2}\bigr)
\]
exceptions, since $\mu^{-1}\ll MU^{-1/2}$ and $M=U^{o(1)}$.
\end{proof}

\section*{Role of AI}
AI assisted the derivations, the computer verification, the formalization, the literature search and the exposition under the author's direction. The Lean kernel checks the formal proofs; process-separated AI reviews compared the formal statements with this paper. Process-separated AI reviews checked the proofs and certificates; they are not independent expert peer review, and no independent human expert has examined the proofs. The release repository records the sources, the reviews and their dispositions.

\section*{Release history}
{\sloppy Version 1.0.0 was released publicly at {\def\UrlBreaks{\do\/\do-}\url{https://github.com/jeff-kline/symmetric-regular-hadamard-matrices}} on January 2, 2027, at 23:06 UTC, and its DOI, \href{https://doi.org/10.5281/zenodo.25910755}{doi:10.5281/zenodo.25910755}, was registered in the same minute. This copy differs from it in the title block, this section and the section Role of AI, which the released version lacked.\par}


\begin{thebibliography}{99}
\setlength{\itemsep}{2pt}
\bibitem{DKKOS} D.~\v{Z}.~\Dbar okovi\'c, I.~S.~Kotsireas, K.~Kumar, P.~\'O~Cath\'ain and J.~Seberry, Skew and symmetric Hadamard matrices, preprint, arXiv:2612.12658v1 (2026).
\bibitem{Farrell4P} P.~Farrell, Hadamard orders $4P$ for almost all primes $P\equiv1\pmod8$ via Young's construction, preprint, Hexagon 2612.11821v1 (2026). Not refereed.
\bibitem{Farrell} P.~Farrell, Paired widths at orders four times an odd integer, preprint, Hexagon 2612.10590v1 (2026). Not refereed.
\bibitem{CS02} P.~J.~Cameron and D.~Stark, A prolific construction of strongly regular graphs with the $n$-e.c.~property, Electron.~J.~Combin.~\textbf{9} (2002), R31.
\bibitem{FDF02} D.~G.~Fon-Der-Flaass, New prolific constructions of strongly regular graphs, Adv.~Geom.~\textbf{2} (2002), 301–306.
\bibitem{GS} J.~M.~Goethals and J.~J.~Seidel, Strongly regular graphs derived from combinatorial designs, Canad.~J.~Math.~\textbf{22} (1970), 597–614.
\bibitem{Lab} Hadamard Lab, Quaternary Hadamard matrices at almost all multiples of four, preprint dated 30 December 2026, \url{https://github.com/hadamard-matrix-notes/hadamard/blob/569a714050d8bc02ae95cb0a46d81c3202256f4a/research/BH4m.pdf}. Marked provisional by its authors; not refereed.
\bibitem{HX10} W.~H.~Haemers and Q.~Xiang, Strongly regular graphs with parameters $(4m^4,2m^4+m^2,m^4+m^2,m^4+m^2)$ exist for all $m>1$, European J.~Combin.~\textbf{31} (2010), 1553–1559.
\bibitem{Kolpakov} A.~Kolpakov, Hadamard orders in short intervals, preprint, Hexagon 2612.00445v3 (2026).
\bibitem{lean4} L.~de~Moura and S.~Ullrich, \href{https://doi.org/10.1007/978-3-030-79876-5_37}{The Lean~4 theorem prover and programming language}, CADE-28, Lecture Notes in Comput.~Sci.~\textbf{12699} (2021), 625–635.
\bibitem{mathlib} The mathlib Community, \href{https://doi.org/10.1145/3372885.3373824}{The Lean mathematical library}, CPP 2020, 367–381.
\bibitem{SB17} J.~Seberry and N.~A.~Balonin, Two infinite families of symmetric Hadamard matrices, Australas.~J.~Combin.~\textbf{69} (2017), 349–357.
\bibitem{SY90} J.~Seberry and M.~Yamada, On the products of Hadamard matrices, Williamson matrices and other orthogonal matrices using M-structures, J.~Combin.~Math.~Combin.~Comput.~\textbf{7} (1990), 97–137.
\bibitem{Meisner92} D.~B.~Meisner, On a construction of regular Hadamard matrices, Atti Accad.~Naz.~Lincei Rend.~Lincei Mat.~Appl.~(9) \textbf{3} (1992), 233–240.
\bibitem{Muzychuk07} M.~Muzychuk, A generalization of Wallis–Fon-Der-Flaass construction of strongly regular graphs, J.~Algebraic Combin.~\textbf{25} (2007), 169–187.
\bibitem{MX06} M.~Muzychuk and Q.~Xiang, Symmetric Bush-type Hadamard matrices of order $4m^4$ exist for all odd $m$, Proc.~Amer.~Math.~Soc.~\textbf{134} (2006), 2197–2204.
\bibitem{Sardari} N.~T.~Sardari, \href{https://doi.org/10.1215/00127094-2019-0007}{Optimal strong approximation for quadratic forms}, Duke Math.~J.~\textbf{168} (2019), 1887–1927.
\bibitem{Vatskishan} K.~Kumar, New families and orders of skew-Hadamard and symmetric Hadamard matrices, manuscript and repository (2026), files PROPUS\_WEIGHING.md and PROPUS\_MIYAMOTO.md at commit d885022, \url{https://github.com/vatskishan03/Hadamard/tree/d885022144ba6bf4efa8315e14871a3736947527}, Apache License 2.0.
\bibitem{Wallis71} W.~D.~Wallis, Construction of strongly regular graphs using affine designs, Bull.~Austral.~Math.~Soc.~\textbf{4} (1971), 41–49; corrigendum, \textbf{5} (1971), 431.
\bibitem{WW72} J.~Wallis and A.~L.~Whiteman, \href{https://doi.org/10.1017/S0004972700044993}{Some classes of Hadamard matrices with constant diagonal}, Bull.~Austral.~Math.~Soc.~\textbf{7} (1972), 233–249.
\bibitem{WW75} J.~Seberry Wallis and A.~L.~Whiteman, \href{https://doi.org/10.1017/S0004972700024096}{Some results on weighing matrices}, Bull.~Austral.~Math.~Soc.~\textbf{12} (1975), 433–447.
\bibitem{XL} M.~Y.~Xia and G.~Liu, An infinite class of supplementary difference sets and Williamson matrices, J.~Combin.~Theory Ser.~A \textbf{58} (1991), 310–317.
\bibitem{XXS} T.~Xia, M.~Xia and J.~Seberry, \href{https://ajc.maths.uq.edu.au/pdf/27/ajc_v27_p263.pdf}{Regular Hadamard matrix, maximum excess and SBIBD}, Australas.~J.~Combin.~\textbf{27} (2003), 263–275.
\bibitem{Yamada89} M.~Yamada, Some new series of Hadamard matrices, J.~Austral.~Math.~Soc.~Ser.~A \textbf{46} (1989), 371–383.
\bibitem{Young} C.~Young, Almost all multiples of eight are Hadamard orders, preprint, Hexagon 2612.10047v1 (2026). Not refereed.
\end{thebibliography}
\end{document}